\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{newunicodechar}
\usepackage{upquote}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{≥}{\ensuremath{\ge}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{ₜ}{\ensuremath{{}_t}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∫}{\ensuremath{\textstyle\int}}
\newunicodechar{⁻}{\ensuremath{{}^-}}
\newunicodechar{ᵐ}{\ensuremath{{}^m}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{³}{\ensuremath{{}^3}}
\newunicodechar{₀}{\ensuremath{{}_0}}
\newunicodechar{⁰}{\ensuremath{{}^0}}
\newunicodechar{∈}{\ensuremath{\in}}
\usepackage{microtype,enumitem,fancyvrb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks,pdfauthor={},pdftitle={Locally Hölder homeomorphisms and surfaces in the Heisenberg group with exponent above one half}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{maintheorem}{Theorem}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Hei}{\mathbb H}
\newcommand{\dc}{d_{\mathrm{c}}}
\newcommand{\dg}{d_{\mathrm{R}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{Im}}

\title[H\"older homeomorphisms and surfaces in the Heisenberg group]{Locally H\"older homeomorphisms and surfaces in the Heisenberg group with exponent above one half}
\thanks{\textsuperscript{*}The proofs, the Lean formalization and the text were produced by AI models: GPT-6.3 Astra (OpenAI) and Claude Opus 5.5 and 5.6 (Anthropic).}
\thanks{Lean checked the proofs of Theorems~\ref{main} and~\ref{surface}}
\dedicatory{\normalsize\upshape Hang Lu Su\textsuperscript{*}}
\date{January 2027}
\subjclass[2020]{Primary 53C17; Secondary 30L05, 37D20, 22E25}
\keywords{Heisenberg group, Carnot--Carath\'eodory metric, H\"older homeomorphism, H\"older embedding, expanding map, corrugation}

\begin{document}
\emergencystretch=1em

\begin{abstract}
We study H\"older maps into the first Heisenberg group with its Carnot--Carath\'eodory metric. We prove that for some $\alpha>\frac12$ there is a homeomorphism from $\R^3$ onto this group that is $\alpha$-H\"older on bounded sets. We also prove that for every $0<\alpha<\frac23$ there is a topological embedding of the plane into it that is $\alpha$-H\"older on bounded sets. Gromov's work of 1996 raised the question of which exponents are possible, and showed that for embedded surfaces, and hence for homeomorphisms from $\R^3$, they are at most $\frac23$. We do not determine the supremum of the exponents for homeomorphisms, and we do not treat exponent $\frac23$. Numerical experiments of Haj\l asz, Mirra and Schikorra suggested the result on surfaces (arXiv:2303.12960). Haj\l asz and Schikorra proposed embedded discs with exponent $\frac12+\frac1{1800}$ in a preliminary manuscript of September 2026, which they describe as not yet verified. The homeomorphism conjugates an expanding perturbation of a dilation to the dilation, and the surfaces are limits of iterated corrugations. Both proofs are formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

This paper is about H\"older maps from Euclidean spaces into the first Heisenberg group with its Carnot--Carath\'eodory metric. We construct a homeomorphism from $\R^3$ with some exponent above $\frac12$, and embeddings of the plane with every exponent below $\frac23$.

Let $\Hei$ be the first Heisenberg group, that is, $\C\times\R$ with the product
\begin{equation}\label{product}
(z,t)(z',t')=\bigl(z+z',\,t+t'+\tfrac12\omega(z,z')\bigr),\qquad \omega(z,z')=\im(\bar z z')=xy'-yx',
\end{equation}
where $z=x+iy$ and $z'=x'+iy'$. A curve $(z,t)\colon[0,1]\to\Hei$ is \emph{horizontal} if its coordinates are absolutely continuous and $\dot t=\frac12\omega(z,\dot z)$ almost everywhere, and its length is then $\int_0^1|\dot z|$. The \emph{Carnot--Carath\'eodory distance} $\dc(p,q)$ is the infimum of the lengths of the horizontal curves from $p$ to $q$. It induces the usual topology of $\R^3$, but its Hausdorff dimension is $4$ \cite[\S1]{WY}.

\begin{maintheorem}\label{main}
There are $\alpha>\frac12$ and a homeomorphism $F\colon\R^3\to(\Hei,\dc)$ such that for every bounded set $B\subset\R^3$ there is a constant $C$ with
\[
\dc(F(p),F(q))\le C\,|p-q|^{\alpha}\qquad\text{for all }p,q\in B.
\]
\end{maintheorem}

\begin{maintheorem}\label{surface}
For every $0<\alpha<\frac23$ there is a topological embedding $h\colon\R^2\to(\Hei,\dc)$ such that for every bounded set $B\subset\R^2$ there is a constant $C$ with
\[
\dc(h(v),h(v'))\le C\,|v-v'|^{\alpha}\qquad\text{for all }v,v'\in B.
\]
\end{maintheorem}

Gromov's work \cite{Gromov} raised questions about the possible exponents of H\"older maps and homeomorphisms between Carnot--Carath\'eodory spaces. He proved \cite[0.6.C, 2.1]{Gromov} that surfaces embedded in $\Hei$ have Hausdorff dimension at least $3$, a result that he also attributes to Pansu; see Wenger and Young \cite[\S1]{WY}. As Wenger and Young explain there, it follows that an $\alpha$-H\"older embedding of a surface has $\alpha\le\frac23$, and that the same bound holds for homeomorphisms from $\R^3$ to $\Hei$ that are locally $\alpha$-H\"older. Other proofs of such bounds are due to Z\"ust~\cite[Theorem~1.3]{Zust}, to Balogh, Kozhevnikov and Pansu \cite[Theorem~1]{BKP} and, for embeddings of discs, to Haj\l asz and Schikorra \cite[Corollary~1.3]{HS}. The identity map in the coordinates above is $\frac12$-H\"older on bounded sets \cite[\S1]{HS}, so the question is about exponents between $\frac12$ and $\frac23$.

The case of homeomorphisms from $\R^3$ to $\Hei$ is known as the H\"older equivalence problem. Pansu \cite[\S1.1]{Pansu} writes that Gromov conjectured that a homeomorphism from an open set in $\R^3$ to $\Hei$ that is H\"older with exponent $\alpha$ has $\alpha\le\frac12$. Jung \cite{Jung} writes that it is unknown if there is a locally $\alpha$-H\"older homeomorphism for any $\frac12<\alpha\le\frac23$. Theorem~\ref{main} gives one for some $\alpha>\frac12$. Hence $\frac12$ is not an upper bound for the possible local H\"older exponents. We make no attempt to optimize the exponent. For homeomorphisms we do not determine the supremum of the possible exponents or whether it is attained.

Wenger and Young \cite[\S1]{WY} write that it is an open question whether there are $\alpha$-H\"older embeddings from $\R^2$ to $\Hei$ for $\frac12<\alpha<\frac23$, and refer to \cite[0.5.D]{Gromov}. For all these $\alpha$, Theorem~\ref{surface} gives embeddings that are $\alpha$-H\"older on bounded sets. By the results cited above, no exponent larger than $\frac23$ is possible. We do not treat the exponent $\frac23$ itself. Haj\l asz and Schikorra \cite[\S1]{HS} write that Gromov conjectured that an $\alpha$-H\"older embedding of $\R^2$ into $\Hei$ has $\alpha\le\frac12$. Theorem~\ref{surface} also gives embeddings with larger exponents. Le~Donne and Z\"ust \cite{LDZ} describe properties that embedded surfaces with exponent above $\frac12$ must have.

Haj\l asz and Schikorra \cite[\S1]{HS} report that numerical experiments by Haj\l asz, Mirra and Schikorra in 2015 suggested that embeddings could exist for every exponent below $\frac23$, and Theorem~\ref{surface} agrees with this. In a preliminary manuscript dated 6 September 2026, Haj\l asz and Schikorra \cite{HSdraft} proposed a construction of embedded discs by convex integration, with exponent $\frac12+\frac1{1800}$ and more generally every exponent in $(\frac12,\frac{4925}{9839})$. They state that its calculations have not yet been verified by the human authors. We knew of this manuscript when we found our proofs. In its \S10.3 they point out that a construction using characteristic flows would need uniform bounds on their inverse derivatives, and a comparison of the separation of points at a finite stage with the remaining displacement. Our proof of Theorem~\ref{surface} uses characteristic flows, and Proposition~\ref{step}(ii) bounds the inverse derivatives of each step. Instead of comparing separations, we show in Section~\ref{sec:iterate} that the inverses of the projected parametrizations converge uniformly. The manuscript concerns discs, and we found nothing in it about homeomorphisms from $\R^3$. In the Heisenberg groups $\Hei^n$ with $n\ge3$, Schikorra \cite{Schikorra} constructs embeddings of the ball of dimension $n+1$ with exponents above $\frac12$.

For Theorem~\ref{main} we start from a construction of Wenger and Young \cite{WY}. They obtain a locally H\"older map as a limit of compositions of rescaled copies of a single map, and estimate its exponent from the growth of the Lipschitz constants of the compositions. With a suitable choice of the single map, the exponent is as close to $\frac23$ as one likes. But the map collapses large regions, so the limit is not injective. We use instead an expanding homeomorphism $T$ at bounded distance from the dilation $\delta_m(z,t)=(mz,m^2t)$. The limit
\[
h=\lim_{n\to\infty}\delta_m^{-n}\circ T^n
\]
is then a homeomorphism with $h\circ T=\delta_m\circ h$. This is the classical conjugacy between expanding maps of Shub \cite{Shub} and Franks \cite{Franks}. If $T$ is $L$-Lipschitz for the left-invariant Riemannian distance $\dg$ defined in Section~\ref{sec:metrics}, then $h$ is H\"older with exponent $\log m/\log L$ on bounded sets. This exponent is larger than $\frac12$ if $L<m^2$.

The dilation $\delta_m$ multiplies vertical components by $m^2$, so we look for a map that stretches vertical vectors less than the dilation does. Along a vertical line, we add to the identity a small horizontal motion that turns as $t$ grows, such that the vertical component of the derivative along the line becomes smaller than $1$. Each of the motions that we use vanishes at some points, where nothing is gained. So we superpose four of them with different frequencies, such that at every point at least one has modulus $1$, and a small vertical correction removes the interaction between them. Call the resulting map $S$. In $T=\delta_R\circ S\circ\delta_R$, with $m=R^2$, the vertical component of the derivative along vertical lines is multiplied by $R^4$, and all other components are of order at most $R^3$. For large $R$ the vertical component dominates, and $L<R^4=m^2$.

For Theorem~\ref{surface} we work with graphs of functions $x=u(y,s)$ in suitable coordinates. Every such graph is covered by curves called its characteristics, and we corrugate the graph along them. At scale $a$, we change the time at which each characteristic is traversed by a small, rapidly oscillating amount, and then we compress the graph transversely to the characteristics. We choose the corrections such that two large terms cancel. As a result, before rescaling, the transverse component of the new tangent vector is at most of order $a$ times the norm of the original vector, and its component along the characteristics is at most of order $a^{-1}$ times that norm. We then apply the inverse of the dilation $\delta_{a^2}$ and repeat. At every step we lose a constant factor that does not depend on $a$, so we get every exponent below $\frac23$ by taking $a$ small. The inverse of every step contracts tangent vectors, in norms adapted to the graphs. Together with the bounds on the displacements, this shows that the inverses of the projected parametrizations converge uniformly, and we use this to show that the limit is injective.

Section~\ref{sec:metrics} compares the metrics on $\Hei$. Sections~\ref{sec:conj}, \ref{sec:S} and~\ref{sec:proof} prove Theorem~\ref{main}, and Sections~\ref{sec:step} and~\ref{sec:iterate} prove Theorem~\ref{surface}. Section~\ref{sec:lean} describes the formalization.

\section{The two metrics}\label{sec:metrics}

In coordinates, the left-invariant vector field on $\Hei$ with value $(\zeta,\tau)\in\C\times\R$ at the identity $e=(0,0)$ has the value
\begin{equation}\label{frame}
\bigl(\zeta,\ \tau+\tfrac12\omega(z,\zeta)\bigr)\quad\text{at } (z,t).
\end{equation}
We use the left-invariant fields $X$, $Y$ and $Z$ with values $(1,0)$, $(i,0)$ and $(0,1)$ at $e$, that is,
\[
X=\partial_x-\tfrac y2\partial_t,\qquad Y=\partial_y+\tfrac x2\partial_t,\qquad Z=\partial_t.
\]
We call $\zeta$ the horizontal and $\tau$ the vertical component of the tangent vector \eqref{frame}, and $(|\zeta|^2+\tau^2)^{1/2}$ its norm. Let $\dg$ be the distance of the left-invariant Riemannian metric with this norm, that is, the infimum of the integral of the norm of the velocity over absolutely continuous curves. Both $\dg$ and $\dc$ are left-invariant, and $\dg\le\dc$, since horizontal curves are the curves whose velocity has vertical component zero. Both are metrics: curves can be reversed and joined, the curves in the proof of Lemma~\ref{metrics}(i) show that $\dc$ is finite, the segment in the proof of (iv) shows that $\dg$ is finite, and (ii) shows that distinct points have positive distance.

For $r>0$, the dilation $\delta_r(z,t)=(rz,r^2t)$ is an automorphism of $\Hei$. It multiplies $\dc$ by $r$. Its derivative multiplies horizontal components by $r$ and vertical ones by $r^2$.

\begin{lemma}\label{metrics}
\begin{enumerate}
\item We have $\dc(e,(z,t))\le|z|+4|t|^{1/2}$.
\item If $\dg(e,(x+iy,t))\le r$, then $|x|,|y|\le r$ and $|t|\le r+r^2$.
\item If $\dg(p,q)\le1$, then $\dc(p,q)\le10\,\dg(p,q)^{1/2}$.
\item If $p=(z,t)$ and $q$ are points with $|p|\le M$, then $\dg(p,q)\le(3+M)|p-q|$.
\item Both metrics induce the usual topology of $\R^3$, and both are complete.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $t\ne0$ let $r=(|t|/\pi)^{1/2}$, and let $\sigma=\pm1$ be the sign of $t$. The curve
\[
s\mapsto\Bigl(r(\cos2\pi s-1)+i\sigma r\sin2\pi s,\ \tfrac12\sigma r^2(2\pi s-\sin2\pi s)\Bigr),\qquad0\le s\le1,
\]
is horizontal, has constant speed $2\pi r$ and joins $e$ to $(0,t)$. Its length is $2(\pi|t|)^{1/2}\le4|t|^{1/2}$. The segment from $(0,t)$ to $(z,t)$ is horizontal and has length $|z|$.

(ii) Let a curve $(z(s),t(s))$ from $e$ have length $\ell$, and let $(\zeta,\tau)$ be the components of its velocity. Write $z=x+iy$ and $\zeta=\xi+i\eta$. Then $|x(s)|,|y(s)|\le\ell$ for all $s$, and $\dot t=\tau+\frac12(x\eta-y\xi)$ by \eqref{frame}, so $|\dot t|\le|\tau|+\ell|\zeta|$ and the endpoint satisfies $|t|\le\ell+\ell^2$. Let $\ell$ tend to $\dg(e,(z,t))$.

(iii) By left invariance let $p=e$ and $q=(z,t)$, and put $r=\dg(e,q)\le1$. By (ii), $|z|\le2r\le2r^{1/2}$ and $|t|\le r+r^2\le4r$. By (i), $\dc(e,q)\le2r^{1/2}+4(4r)^{1/2}=10r^{1/2}$.

(iv) The curve $s\mapsto(sz,st)$ has velocity with components $(z,t)$, since $\omega(z,z)=0$. Hence $\dg(e,(x+iy,t))\le(x^2+y^2+t^2)^{1/2}\le|x|+|y|+|t|$. Let $p=(x+iy,t)$ and $q=(x'+iy',t')$. By left invariance,
\begin{equation}\label{coord}
\dg(p,q)\le|x'-x|+|y'-y|+\bigl|t'-t-\tfrac12(x(y'-y)-y(x'-x))\bigr| .
\end{equation}
Since $|x|,|y|\le M$, the right-hand side is at most $(3+M)|p-q|$.

(v) By (iii) and $\dg\le\dc$, the two metrics induce the same topology. By \eqref{coord}, points that are close to $p$ in $\R^3$ are close for $\dg$. Conversely, let $p=(x+iy,t)$, $q=(x'+iy',t')$ and $r=\dg(p,q)$. By (ii) applied to $p^{-1}q$, we have $|x'-x|,|y'-y|\le r$ and $|t'-t-\frac12(x(y'-y)-y(x'-x))|\le r+r^2$, so $|t'-t|\le r(1+r+|x|+|y|)$, and $q$ is close to $p$ in $\R^3$ if $r$ is small. Given a Cauchy sequence for $\dg$, the distances between its members are bounded, so the coordinates $x$ and $y$ are bounded, and by these estimates all three coordinates form Cauchy sequences. Hence the coordinates converge, and the sequence converges for $\dg$. A Cauchy sequence for $\dc$ is one for $\dg$, hence converges.
\end{proof}

We use the following standard fact. If $L>0$, $f\colon\Hei\to\Hei$ is differentiable and $\|Df_p v\|\le L\|v\|$ for all $p$ and $v$, then $f$ is $L$-Lipschitz for $\dg$. Indeed, $f$ is Lipschitz in coordinates on compact sets, so by the chain rule it maps an absolutely continuous curve from $p$ to $q$ to one from $f(p)$ to $f(q)$ whose length is at most $L$ times as large, and we take the infimum over all such curves.

\section{The conjugacy lemma}\label{sec:conj}

\begin{proposition}\label{conj}
Let $T\colon\Hei\to\Hei$ be a bijection, and let $m,\lambda,L>1$ and $K\ge0$ be constants such that, for all $p,q\in\Hei$,
\begin{enumerate}
\item $\dc(T(p),\delta_m(p))\le K$,
\item $\dg(T(p),T(q))\ge\lambda\,\dg(p,q)$, and
\item $\dg(T(p),T(q))\le L\,\dg(p,q)$.
\end{enumerate}
Put $\alpha=\log m/\log L$. Then there is a homeomorphism $h\colon\Hei\to\Hei$ with $h\circ T=\delta_m\circ h$, with $\dc(h(p),p)\le K/(m-1)$ for all $p$, and with
\begin{equation}\label{holder}
\dc(h(p),h(q))\le m\Bigl(10+\frac{2K}{m-1}\Bigr)\dg(p,q)^{\alpha}\qquad\text{whenever }\dg(p,q)\le1.
\end{equation}
\end{proposition}

\begin{proof}
Write $\delta=\delta_m$. Both $T$ and $T^{-1}$ are continuous, by (iii) and (ii).

\emph{The map $h$.} Let $h_n=\delta^{-n}\circ T^n$. Since $\delta^{-n-1}$ multiplies $\dc$ by $m^{-n-1}$, (i) gives
\[
\dc(h_{n+1}(p),h_n(p))=m^{-n-1}\,\dc\bigl(T(T^np),\delta(T^np)\bigr)\le Km^{-n-1}.
\]
Since $\dg\le\dc$ and $\dg$ is complete, $h_n$ converges uniformly for $\dg$ to a continuous map $h$. Upper bounds for $\dc$ pass to limits for $\dg$: if $\dc(x,y_k)\le b$ for all large $k$ and $\dg(y_k,y)\to0$, then $\dc(x,y)\le b+10\,\dg(y_k,y)^{1/2}$ for all large $k$ by Lemma~\ref{metrics}(iii), so $\dc(x,y)\le b$. Summing the bounds above, we get
\begin{equation}\label{approx}
\dc(h_n(p),h(p))\le\sum_{k\ge n}Km^{-k-1}=\frac{K}{m-1}\,m^{-n}
\end{equation}
for all $n\ge0$. For $n=0$ this is $\dc(h(p),p)\le K/(m-1)$. Letting $n$ tend to infinity in $h_n\circ T=\delta\circ h_{n+1}$, we get $h\circ T=\delta\circ h$.

\emph{The inverse.} Let $k_n=T^{-n}\circ\delta^n$. By (ii), $T^{-1}$ is $\lambda^{-1}$-Lipschitz for $\dg$. Let $q=\delta^n(p)$ and $r=T^{-1}(\delta(q))$. Since $\delta(q)=T(r)$, (i) gives
\[
\dg(k_{n+1}(p),k_n(p))\le\lambda^{-n}\,\dg(r,q)\le\lambda^{-n}\,\dc(r,q)=\lambda^{-n}m^{-1}\,\dc(\delta(r),T(r))\le\frac Km\lambda^{-n}.
\]
Hence $k_n$ converges uniformly for $\dg$ to a continuous map $k$.

We have $h\circ k=\id$. Indeed, let $q=\delta^n(p)$ and $y=k_n(p)=T^{-n}(q)$. Then $\delta^n(h(y))=h(T^n(y))=h(q)$, so
\[
\dc(h(k_n(p)),p)=m^{-n}\,\dc(h(q),q)\le\frac{Km^{-n}}{m-1},
\]
and we let $n$ tend to infinity, using Lemma~\ref{metrics}(v) and the continuity of $h$. Moreover $h$ is injective. If $h(p)=h(q)$, then $\dc(h_n(p),h_n(q))\le\frac{2K}{m-1}m^{-n}$ by \eqref{approx}. Since $\dc(h_n(p),h_n(q))=m^{-n}\,\dc(T^np,T^nq)$, we get by (ii)
\[
\lambda^n\,\dg(p,q)\le\dg(T^np,T^nq)\le\dc(T^np,T^nq)\le\frac{2K}{m-1}
\]
for every $n$, and $p=q$. Hence $h$ is a bijection with inverse $k$, and both are continuous.

\emph{The H\"older bound.} Let $0<\dg(p,q)\le1$, and let $n\ge0$ be an integer with $L^{-n-1}<\dg(p,q)\le L^{-n}$. By (iii), $\dg(T^np,T^nq)\le1$, so $\dc(T^np,T^nq)\le10$ by Lemma~\ref{metrics}(iii). Hence $\dc(h_n(p),h_n(q))=m^{-n}\,\dc(T^np,T^nq)\le10\,m^{-n}$. By the triangle inequality and \eqref{approx},
\[
\dc(h(p),h(q))\le\dc(h(p),h_n(p))+\dc(h_n(p),h_n(q))+\dc(h_n(q),h(q))\le m^{-n}\Bigl(10+\frac{2K}{m-1}\Bigr).
\]
Finally $m=L^{\alpha}$, so $m^{-n}=m\,(L^{-n-1})^{\alpha}<m\,\dg(p,q)^{\alpha}$.
\end{proof}

\section{A perturbation of the identity}\label{sec:S}

\subsection{Phases}
Let $\chi\colon\R\to[0,1]$ be a smooth function with $\chi=1$ on $[-\frac12,\frac12]$ and $\chi=0$ outside $(-\frac9{10},\frac9{10})$, and let $\beta(x+iy)=\chi(x)\chi(y)$. We regard $\Z^2$ as a subset of $\C$. Let $N_1,\dots,N_4$ be the cosets of $2\Z^2$ in $\Z^2$ that contain $0$, $1$, $i$ and $1+i$, in this order. For $z\in\C$ let $n_j(z)$ be a nearest point of $N_j$, found by rounding each coordinate, so that the coordinates of $z-n_j(z)$ are at most $1$ in absolute value. Define
\[
f_j(z,t)=\beta(z-n)\,e^{ij(t-\frac12\omega(n,z))}\quad\text{with }n=n_j(z),\qquad j=1,\dots,4.
\]
If $z'$ differs from $z$ by less than $\frac1{20}$ in each coordinate and $n_j(z')\ne n_j(z)$, then $\beta(z'-n)=0$ both for $n=n_j(z)$ and for $n=n_j(z')$. So near each point $f_j$ agrees with the formula for the fixed point $n=n_j(z)$, and $f_j$ is differentiable.

\begin{lemma}\label{phases}
\begin{enumerate}
\item We have $Zf_j=ij\,f_j$.
\item We have $\sum_{j=1}^4j\,|f_j|^2\ge1$.
\item The functions $f_j$, $Xf_j$, $Yf_j$ and $Zf_j$ are bounded.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) holds since $Z=\partial_t$. For (ii), let $(z,t)\in\Hei$. Round each coordinate $c$ of $z$ to a nearest integer $r$, and let $e\in\{0,1\}$ be the parity of $r$. The nearest point of $e+2\Z$ to $c$ is at distance at most $|c-r|\le\frac12$. The two parities determine a coset $N_j$, and both coordinates of $z-n_j(z)$ are at most $\frac12$ in absolute value. So $\beta(z-n_j(z))=1$ and $|f_j(z,t)|=1$. For (iii), let $n=n_1+in_2$ be the nearest point, and put $a=x-n_1$, $b=y-n_2$ and $\phi=j(t-\frac12\omega(n,z))$. Then
\begin{align*}
Xf_j&=\bigl(\chi'(a)\chi(b)-\tfrac{ij}2\,b\,\chi(a)\chi(b)\bigr)e^{i\phi},\\
Yf_j&=\bigl(\chi(a)\chi'(b)+\tfrac{ij}2\,a\,\chi(a)\chi(b)\bigr)e^{i\phi}.
\end{align*}
These are bounded, since $\chi'$ is bounded, $|\chi(s)|\le1$, $|s\chi(s)|\le1$ and $j\le4$.
\end{proof}

\subsection{The perturbation}
Put
\[
u=\sum_{j=1}^4f_j,\qquad w=\sum_{1\le j<l\le4}\frac{j+l}{2(l-j)}\,\im(\bar f_jf_l).
\]
Write $u=u_1+iu_2$ with real $u_1$ and $u_2$. By Lemma~\ref{phases} there is a constant $M\ge1$ that bounds the absolute values of $u_1$, $u_2$ and $w$ and of their derivatives along $X$, $Y$ and $Z$. We fix it, and put
\begin{equation}\label{eps}
\begin{gathered}
\eps=\frac1{100M^2},\qquad g(p)=(\eps u(p),\,\eps^2w(p)),\qquad S(p)=p\cdot g(p),\\
R=10^4M^4,\qquad \lambda=\frac{0.44\,R^2}{1+2\eps M}+\frac12 .
\end{gathered}
\end{equation}

In coordinates, $S$ is the map $(z,t)\mapsto\bigl(z+\eps u,\,t+\eps^2w+\frac\eps2\omega(z,u)\bigr)$. The following function appears in the vertical component of its derivative. Put
\[
\theta=1+\eps^2\bigl(Zw-\tfrac12\omega(u,Zu)\bigr).
\]

\begin{lemma}\label{vertical}
We have $\theta=1-\frac{\eps^2}2\sum_{j=1}^4j\,|f_j|^2$. In particular, $0\le\theta\le1-\frac{\eps^2}2$.
\end{lemma}

\begin{proof}
Write $f_j=A_j+iB_j$ with real $A_j$ and $B_j$. By Lemma~\ref{phases}(i), $ZA_j=-jB_j$ and $ZB_j=jA_j$. Hence
\[
\omega(u,Zu)=u_1\,Zu_2-u_2\,Zu_1=\sum_{j,l}l\,(A_jA_l+B_jB_l)=\sum_jj\,|f_j|^2+\sum_{j<l}(j+l)(A_jA_l+B_jB_l).
\]
Also $\im(\bar f_jf_l)=A_jB_l-B_jA_l$, and $Z(A_jB_l-B_jA_l)=(l-j)(A_jA_l+B_jB_l)$, so
\[
Zw=\sum_{j<l}\tfrac12(j+l)(A_jA_l+B_jB_l).
\]
The mixed terms cancel, which proves the formula. The upper bound is Lemma~\ref{phases}(ii). The lower bound holds since $|\theta-1|=\eps^2\bigl|Zw-\frac12\omega(u,Zu)\bigr|\le\eps^2(M+M^2)\le3\eps M^2=\frac3{100}$.
\end{proof}

\begin{lemma}\label{S}
The map $S$ is a bijection, and $S^{-1}$ is $R^2/\lambda$-Lipschitz for $\dg$.
\end{lemma}

\begin{proof}
\emph{Bijectivity.} For $q\in\Hei$, the equation $S(p)=q$ says that $p$ is a fixed point of $\Phi_q(p)=q\cdot g(p)^{-1}$. Put $\kappa=0.56-(1+2\eps M)/(2R^2)$. Then $0.12\le\kappa<1$ and $R^2(1-\kappa)=(1+2\eps M)\lambda$. We show that the derivative of $p\mapsto g(p)^{-1}=(-\eps u,-\eps^2w)$ has norm at most $0.12$ for $\dg$. Let $V$ be a left-invariant field of norm $1$. Then $|Vu_1|$, $|Vu_2|$ and $|Vw|$ are at most $3M$, so $|\omega(u,Vu)|\le6M^2$. By \eqref{frame}, the derivative of $g^{-1}$ takes $V$ to a vector with horizontal component $-\eps Vu$ and vertical component $-\eps^2Vw-\frac12\eps^2\omega(u,Vu)$. Its norm is at most the sum of the absolute values of its three real components, so at most $6\eps M+3\eps^2M+3\eps^2M^2\le12\eps M^2=0.12$. Since $0.12\le\kappa$ and left translation by $q$ preserves $\dg$, the map $\Phi_q$ is $\kappa$-Lipschitz. Since $\dg$ is complete, $\Phi_q$ has exactly one fixed point by Banach's fixed point theorem.

\emph{The inverse.} In coordinates, right translation by $(v,s)$ is the map $(z,t)\mapsto(z+v,\,t+s+\frac12\omega(z,v))$. By \eqref{frame}, its derivative takes a vector with components $(\zeta,\tau)$ to one with components $(\zeta,\tau+\omega(\zeta,v))$, so it is $(1+2c)$-Lipschitz for $\dg$ if both coordinates of $v$ are at most $c$ in absolute value. Let $S(p)=q$ and $S(p')=q'$. For $v=-\eps u(p')$ we can take $c=\eps M$. Since $p=q\cdot g(p)^{-1}$ and $p'=q'\cdot g(p')^{-1}$, we get
\begin{align*}
\dg(p,p')&\le\dg\bigl(q\,g(p)^{-1},q\,g(p')^{-1}\bigr)+\dg\bigl(q\,g(p')^{-1},q'g(p')^{-1}\bigr)\\
&\le\kappa\,\dg(p,p')+(1+2\eps M)\,\dg(q,q').
\end{align*}
Hence $\dg(p,p')\le\frac{1+2\eps M}{1-\kappa}\,\dg(q,q')=\frac{R^2}\lambda\,\dg(q,q')$.
\end{proof}

\section{Proof of the theorem on homeomorphisms}\label{sec:proof}

Let $M$, $\eps$, $R$, $\lambda$ and $S$ be as in Section~\ref{sec:S}, and put
\[
m=R^2,\qquad T=\delta_R\circ S\circ\delta_R,\qquad L=R^4\Bigl(1-\frac{\eps^2}4\Bigr),\qquad K=2R\eps M+4R\eps M^{1/2}.
\]

\begin{proposition}\label{T}
The map $T$ satisfies the hypotheses of Proposition~\ref{conj} with these $m$, $\lambda$, $L$ and $K$.
\end{proposition}

\begin{proof}
\emph{Hypothesis \textup{(i)}.} Since $\delta_R$ is an automorphism, $T(p)=\delta_{R^2}(p)\cdot\delta_R(g(\delta_R(p)))$. By left invariance and Lemma~\ref{metrics}(i), $\dc(T(p),\delta_m(p))=\dc(\delta_R(g(\delta_R(p))),e)\le2R\eps M+4R\eps M^{1/2}=K$.

\emph{Hypothesis \textup{(ii)}.} The map $T$ is a bijection, since $S$ and $\delta_R$ are, and $T^{-1}=\delta_R^{-1}\circ S^{-1}\circ\delta_R^{-1}$. The derivative of $\delta_R^{-1}$ multiplies components by $R^{-1}$ and $R^{-2}$, so $\delta_R^{-1}$ is $R^{-1}$-Lipschitz for $\dg$. By Lemma~\ref{S}, $T^{-1}$ is $\lambda^{-1}$-Lipschitz, and $\lambda>1$ since $R\ge10^4$ and $\eps M\le\frac1{100}$.

\emph{Hypothesis \textup{(iii)}.} Let $V$ be a left-invariant field with components $(a+ib,c)$, where $a,b,c\in\R$ and $a^2+b^2+c^2=1$. We bound the components of $DT(V)$ at a point $p=(z,t)$. Below, $u=u_1+iu_2$, $w$, $\theta$ and the derivatives along $X$, $Y$ and $Z$ are taken at $\delta_R(p)$. In coordinates,
\[
T(p)=\bigl(R^2z+R\eps u,\ R^4t+R^2\eps^2w+\tfrac12R^3\eps\,\omega(z,u)\bigr).
\]
We differentiate this formula and pass to components by \eqref{frame}. The horizontal component of $DT(V)$ has the two coordinates
\[
R\bigl(Ra+\eps(Ra\,Xu_1+Rb\,Yu_1+R^2c\,Zu_1)\bigr),\qquad
R\bigl(Rb+\eps(Ra\,Xu_2+Rb\,Yu_2+R^2c\,Zu_2)\bigr),
\]
and the vertical component is $R^2(Ra\,c_1+Rb\,c_2+R^2c\,\theta)$ with
\[
c_1=\eps^2Xw+\eps u_2-\tfrac12\eps^2\omega(u,Xu),\qquad c_2=\eps^2Yw-\eps u_1-\tfrac12\eps^2\omega(u,Yu).
\]
Put $\eta=3\eps M^2=\frac3{100}$. For $k=1,2$ the numbers $\eps Xu_k$, $\eps Yu_k$ and $\eps Zu_k$ are at most $\eps M\le\eta$ in absolute value, and $|c_1|,|c_2|\le\eps^2M+\eps M+\eps^2M^2\le\eta$. Since $|a|,|b|,|c|\le1$, each of the two horizontal coordinates of $DT(V)$ is at most $R^2(1+2\eta)+R^3\eta$ in absolute value, and the absolute value of the vertical component is at most $2R^3\eta+R^4\theta$. The norm is at most the sum of the three, so by Lemma~\ref{vertical}
\begin{equation}\label{bound}
\|DT(V)\|\le2R^2(1+2\eta)+4R^3\eta+R^4\Bigl(1-\frac{\eps^2}2\Bigr).
\end{equation}
Now $\eps^2=10^{-4}M^{-4}=1/R$ and $R\ge10^4$. Therefore $2R^2(1+2\eta)+4R^3\eta\le3R^2+\frac{12}{100}R^3\le\frac14R^3=\frac{\eps^2}4R^4$, and the right-hand side of \eqref{bound} is at most $L$. So $T$ is $L$-Lipschitz for $\dg$, by the fact at the end of Section~\ref{sec:metrics}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $h$ be the homeomorphism that Proposition~\ref{conj} gives for $T$. Since $1<L<R^4=m^2$, its exponent satisfies
\[
\alpha=\frac{\log m}{\log L}>\frac12.
\]
Let $F\colon\R^3\to(\Hei,\dc)$ be $h$ composed with the identity map of coordinates, which is a homeomorphism by Lemma~\ref{metrics}(v). Let $B\subset\R^3$ be bounded, and let $M_B$ be a bound for the norms of its points. If $p,q\in B$ and $\dg(p,q)\le1$, then \eqref{holder} and Lemma~\ref{metrics}(iv) give $\dc(F(p),F(q))\le C|p-q|^{\alpha}$ with a constant $C$ that depends only on $B$. If $\dg(p,q)>1$, then $|p-q|\ge1/(3+M_B)$ by Lemma~\ref{metrics}(iv), and $\dc(F(p),F(q))\le\frac{2K}{m-1}+\dc(p,q)$ is bounded on $B\times B$, by the triangle inequality and Lemma~\ref{metrics}(i). So the bound holds on $B$ with a larger constant.
\end{proof}

\section{One step of the surface construction}\label{sec:step}

Sections~\ref{sec:step} and~\ref{sec:iterate} prove Theorem~\ref{surface}. They use Lemma~\ref{metrics}, and their notation is independent of that of Sections~\ref{sec:conj} to~\ref{sec:proof}.

\subsection{Graphs and characteristics}
We use the coordinates $(x,y,s)$ on $\Hei$ with $s=t+\frac12xy$. In these coordinates $\delta_r(x,y,s)=(rx,ry,r^2s)$. On the plane we put $\sigma_r(y,s)=(ry,r^2s)$.

\begin{lemma}\label{dist}
The distance $\dc$ between $(x,y,s)$ and $(x+\xi,y+\eta,s+\rho)$ is at most $|\xi|+|\eta|+4\bigl(|\rho-x\eta|+|\xi\eta|\bigr)^{1/2}$.
\end{lemma}

\begin{proof}
Let $p$ and $p'$ be the two points. By \eqref{product}, the point $p^{-1}p'$ has the coordinates $(\xi,\eta,\rho-x\eta)$, and its $t$-coordinate is $\rho-x\eta-\frac12\xi\eta$. By left invariance $\dc(p,p')=\dc(e,p^{-1}p')$, and the bound follows from Lemma~\ref{metrics}(i).
\end{proof}

We call a pair $(u,K)$ \emph{admissible} if $K\ge1$ and $u\colon\R^2\to\R$ is a bounded smooth function with
\[
|u_s|\le1\qquad\text{and}\qquad|Du|\le K,\qquad\text{where } D=\partial_y+u\,\partial_s.
\]
Let $G_u(y,s)=(u(y,s),y,s)$ parametrize the graph of $u$ in $\Hei$. We call the solutions of $\varphi'(y)=u(y,\varphi(y))$ \emph{characteristics}. Since $u$ is bounded and $|u_s|\le1$, there is exactly one characteristic through each point, and it is defined on all of $\R$. If $\varphi$ and $\psi$ are characteristics with $\varphi(y_0)<\psi(y_0)$, then
\begin{equation}\label{spread}
e^{-|y-y_0|}\le\frac{\psi(y)-\varphi(y)}{\psi(y_0)-\varphi(y_0)}\le e^{|y-y_0|}.
\end{equation}
For fixed $y_0$, the value at $y$ of the characteristic $\varphi$ through $(y_0,s_0)$ is continuously differentiable in $(y,s_0)$, and its derivative in $s_0$ is $\exp\bigl(\int_{y_0}^yu_s(\tau,\varphi(\tau))\,d\tau\bigr)$. We measure a tangent vector $v=(\dot y,\dot s)$ of the plane at a point $m$ by
\[
|v|_u=|\dot y|+|\dot s-u(m)\dot y|.
\]
For $u=0$ this is the $\ell^1$ norm.

\begin{proposition}\label{step}
There are $C\ge1$ and $a_0>0$ with the following property. Let $0<a\le a_0$ and let $(u,K)$ be admissible. Then there are an admissible pair $(u',K')$ with $K'\le CK$ and a homeomorphism $T\colon\R^2\to\R^2$, differentiable at every point, such that for every point $m=(y,s)$ and every tangent vector $v$ at $m$
\begin{enumerate}
\item $|DT(v)|_{u'}\le Ca^{-3}|v|_u$,
\item $|v|_u\le Ca^2\,|DT(v)|_{u'}$,
\item $\dc\bigl(\delta_{a^2}(G_{u'}(T(m))),\,G_u(m)\bigr)\le CKa$, and
\item the point $(Y,S)=\sigma_{a^2}(T(m))$ satisfies $|Y-y|\le Ca$ and $|S-\varphi(Y)|\le Ca^2$, where $\varphi$ is the characteristic of $u$ through $m$.
\end{enumerate}
\end{proposition}

The constant $C$ does not depend on $K$, which enters only through (iii) and the bound for $K'$.

In the rest of this section we fix an admissible pair $(u,K)$ and $0<a\le\frac1{10}$, and we prove Proposition~\ref{step}. We write $C$ for constants $\ge1$ that do not depend on $u$, $K$ and $a$, and that may change from line to line. Finitely many times we require that $a$ is smaller than a positive constant that does not depend on $u$ and $K$. Points of the plane are written $(Y,q)$ when they are related to the point $(y,s)$ by the change of variables below, and then $D=\partial_Y+u\,\partial_q$.

\subsection{The oscillation}
We say that a smooth function $f$ on the plane is \emph{of size} $N$ if
\[
|f|\le N,\quad |f_q|\le\frac N{a^2},\quad |f_{qq}|\le\frac N{a^4},\quad |Df|\le\frac Na,\quad |D(f_q)|\le\frac N{a^3},\quad |D^2f|\le\frac{NK}{a^2}.
\]
If $f_1$ and $f_2$ are of sizes $N_1$ and $N_2$, then $f_1f_2$ is of size $CN_1N_2$. If $f$ is of size $N$ and $f\ge c>0$, then $1/f$ is of size $C$, where $C$ depends only on $N$ and $c$.

Let $\chi\colon\R\to[0,1]$ be smooth, with $\chi=1$ on $[-\frac35,\frac35]$ and $\chi=0$ outside $(-\frac45,\frac45)$. For $i,j\in\Z$ let $q_{ij}$ be the characteristic through $(ja,ia)$, and put
\[
R_{ij}(Y,q)=q-q_{ij}(Y),\qquad \lambda_{ij}=1+(i\bmod2)+2(j\bmod2)\in\{1,2,3,4\}.
\]
Let $0<b\le1$, and define
\[
W(Y,q)=ab\sum_{i,j}\chi\Bigl(\frac{Y-ja}a\Bigr)\chi\Bigl(\frac{R_{ij}}a\Bigr)\sin\Bigl(\frac{\lambda_{ij}R_{ij}}{a^2}\Bigr),\qquad w=a\,W_q.
\]

\begin{lemma}\label{cells}
At every point, the indices $(i,j)$ for which both cutoffs are nonzero have distinct frequencies $\lambda_{ij}$, and for some index both cutoffs are equal to $1$.
\end{lemma}

\begin{proof}
Fix $(Y,q)$, let $\psi$ be the characteristic through it, and let $j_0$ be the smallest integer with $j_0\ge\frac Ya-\frac9{10}$. For $j\in\{j_0,j_0+1\}$ let $i_j=\lfloor\psi(ja)/a\rfloor$. We call the four indices $(i_j,j)$ and $(i_j+1,j)$ the \emph{window} of $(Y,q)$. Their frequencies are distinct, because consecutive integers have different parities. If $j\notin\{j_0,j_0+1\}$, then $|Y-ja|\ge\frac9{10}a$. If $j\in\{j_0,j_0+1\}$ but $(i,j)$ is not in the window, then $|\psi(ja)-ia|\ge a$ and $|Y-ja|\le\frac{11}{10}a$, so $|R_{ij}(Y,q)|\ge e^{-11a/10}a\ge0.89\,a$ by \eqref{spread}. In both cases one of the two cutoffs vanishes, which proves the first claim. For the second claim, we have $-\frac a{10}<Y-j_0a\le\frac9{10}a$, so some $j\in\{j_0,j_0+1\}$ satisfies $|Y-ja|\le\frac35a$. Put $i=i_j$. Then $ia\le\psi(ja)\le(i+1)a$, so $q_{ij}(Y)\le q\le q_{i+1,j}(Y)$. By \eqref{spread}, these two centres are at distance at most $e^{3a/5}a\le\frac65a$, so one of them is at distance at most $\frac35a$ from $q$.
\end{proof}

For indices outside the window, one of the two cutoffs also vanishes at every point $(Y',q')$ with $|Y'-Y|\le\frac a{50}$ and $|R_{ij}(Y',q')-R_{ij}(Y,q)|\le\frac a{50}$. Since $u$ is bounded, all points in a neighbourhood of $(Y,q)$ satisfy this for all $(i,j)$ at once, so the sum is locally finite. If $2\pi a^2\le\frac a{50}$, then the points $(Y,q+r)$ with $|r|\le2\pi a^2$ satisfy it too.

\begin{lemma}\label{osc}
The function $W$ is of size $Cba$, and $w$ is of size $Cb$.
\end{lemma}

\begin{proof}
It suffices to consider one term, by Lemma~\ref{cells}. It has the form $b\,\chi((Y-ja)/a)\,\pi(R)$, where $R=R_{ij}$ and $\pi(r)=a\,\chi(r/a)\sin(\lambda_{ij}r/a^2)$, so that the $n$-th derivative of $\pi$ is at most $Ca^{1-2n}$ for $n\le3$. On its support $|R|\le a$. We have $R_q=1$, and since $q_{ij}$ is a characteristic,
\[
DR=u(Y,q)-u(Y,q_{ij}(Y)),\qquad D^2R=Du(Y,q)-Du(Y,q_{ij}(Y)),
\]
so $|DR|\le|R|\le a$ and $|D^2R|\le2K$. The bounds for $W$ follow from the product and chain rules. For example, $|D^2W|\le Cb\bigl(\frac1a+\frac1{a^3}a^2+\frac1aK\bigr)\le CbK/a$. The function $w$ has the same form with $\pi$ replaced by $a\pi'$, whose $n$-th derivative is at most $Ca^{-2n}$ for $n\le2$, and the same computation applies.
\end{proof}

We now fix $b$, independently of $u$, $K$ and $a$, such that $|DW|\le\frac12$ and $|w|\le1$.

For a function $f$ and $r\in\R$ write $f^{[r]}(Y,q)=f(Y,q+r)$. Let $\ell_m=2\pi ma^2/16$ for $m=0,\dots,15$, and put
\[
k=\frac1{16}\sum_{m=0}^{15}\bigl(w^{[\ell_m]}\bigr)^4.
\]

\begin{lemma}\label{lower}
If $a$ is small enough, then $k\ge b^4/256$.
\end{lemma}

\begin{proof}
Fix $(Y,q)$. By the definition of $w$,
\[
w=b\sum_{i,j}\chi\Bigl(\frac{Y-ja}a\Bigr)\chi\Bigl(\frac{R_{ij}}a\Bigr)\lambda_{ij}\cos\Bigl(\frac{\lambda_{ij}R_{ij}}{a^2}\Bigr)+O(ab).
\]
Replacing $q$ by $q+\ell_m$ adds $\ell_m$ to $R_{ij}$. This changes the cutoffs by $O(a)$ and adds $2\pi\lambda_{ij}m/16$ to the argument of the cosine. Hence $w^{[\ell_m]}(Y,q)=b(v_m+O(a))$ with
\[
v_m=\sum_{\lambda=1}^4c_\lambda\cos\Bigl(\vartheta_\lambda+\frac{2\pi\lambda m}{16}\Bigr),
\]
where $c_\lambda\ge0$ and $\vartheta_\lambda$ do not depend on $m$, because only the four indices in the window of $(Y,q)$ contribute. By Lemma~\ref{cells} there is $\mu$ with $c_\mu\ge1$. Put $g_m=\cos(\vartheta_\mu+2\pi\mu m/16)$. For $\lambda\in\{1,2,3,4\}$ the number $\lambda+\mu$ is not divisible by $16$, and $\lambda-\mu$ is so only if $\lambda=\mu$. Hence, for $\lambda\ne\mu$, the sum over $m$ of the products of $g_m$ with the cosine of frequency $\lambda$ is zero, and $\sum_mv_mg_m=8c_\mu\ge8$. If $a$ is small, then $\sum_mw^{[\ell_m]}g_m\ge4b$. By the Cauchy--Schwarz inequality and $\sum_mg_m^2\le16$, we get $\sum_m(w^{[\ell_m]})^2\ge b^2$. By the same inequality $\sum_m(w^{[\ell_m]})^4\ge b^4/16$, so $k\ge b^4/256$.
\end{proof}

\subsection{The compression}
From now on let $a$ be small enough for Lemma~\ref{lower}. Put
\[
\gamma=\frac1{16}\sum_{m=0}^{15}\frac1{k^{[-\ell_m]}},\qquad
B=-\frac{1-a}{16}\sum_{m=0}^{15}\int_0^{\ell_m}\Bigl(\frac{w^4}{k^{[-\ell_m]}}\Bigr)^{[r]}dr,\qquad Q=1+B_q .
\]

\begin{lemma}\label{Q}
We have $Q=a+(1-a)\gamma w^4$. In particular $Q\ge a$.
\end{lemma}

\begin{proof}
The derivative in $q$ of the $m$-th integral is $(w^{[\ell_m]})^4/k-w^4/k^{[-\ell_m]}$. The average over $m$ of the first terms is $1$, and that of the second terms is $\gamma w^4$. So $B_q=-(1-a)(1-\gamma w^4)$.
\end{proof}

Define
\[
P=1-DW,\qquad g=a(1-a)\gamma w^3,\qquad \tilde u=u+DB+gP .
\]
Then $\frac12\le P\le\frac32$. Since $W_q=w/a$, Lemma~\ref{Q} gives the identity
\begin{equation}\label{key}
g\,W_q=Q-a .
\end{equation}

\begin{lemma}\label{bounds}
We have $1/C\le\gamma\le C$, $a\le Q\le C$ and
\begin{gather*}
|W|\le Ca,\quad |W_q|\le C/a,\quad |g|\le Ca,\quad |B|\le Ca^2,\quad |DB|\le Ca,\\
|\tilde u_q|\le Ca^{-3/2}Q,\qquad \Bigl|D\tilde u+\frac{gP}Q\,\tilde u_q\Bigr|\le CK .
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Shifts.} Let $f$ be of size $N$ and $|r|\le2\pi a^2$. Then $f^{[r]}$ is of size $CN$. Indeed, put $\delta=u-u^{[r]}$. Then $|\delta|\le|r|\le Ca^2$ and
\[
D\bigl(f^{[r]}\bigr)=(Df)^{[r]}+\delta\,(f_q)^{[r]} .
\]
For $f=u$ this shows $|D\delta|\le2K+|\delta|\le CK$. Applying the formula twice, and using $(Df)_q=D(f_q)+u_qf_q$, we get
\[
D^2\bigl(f^{[r]}\bigr)=(D^2f)^{[r]}+2\delta\,(D(f_q))^{[r]}+\delta\,(u_qf_q)^{[r]}+(D\delta)(f_q)^{[r]}+\delta^2(f_{qq})^{[r]},
\]
and every term is at most $CNK/a^2$. The other bounds are similar.

It follows with Lemmas~\ref{osc} and~\ref{lower} that $k$, $\gamma$ and the integrands in $B$ are of size $C$. Hence $k\le C$ and $1/C\le\gamma\le C$, and $g$ is smooth with $|g|\le Ca$. Integrating over intervals of length at most $2\pi a^2$, we get
\[
|B|\le Ca^2,\qquad|DB|\le Ca,\qquad|D^2B|\le CK .
\]
The bounds in the first line of the lemma follow.

\emph{The transverse derivative.} We have $(DB)_q=D(B_q)+u_qB_q=DQ+u_q(Q-1)$, so
\[
\tilde u_q=u_qQ+DQ+g_qP+gP_q .
\]
Since $|w|\le1$, and since $\gamma$ and $w$ are of size $C$,
\[
|DQ|\le\frac Caw^2,\qquad |g_q|\le\frac Caw^2,\qquad |g|\le Ca|w|^3,\qquad |P_q|=|D(W_q)+u_qW_q|\le\frac C{a^2} .
\]
Hence $|\tilde u_q|\le Q+\frac Caw^2$. Lemma~\ref{Q} and $\gamma\ge1/C$ give $w^4\le2C(Q-a)$, so $a^{1/2}w^2\le a+w^4\le CQ$. Therefore $|\tilde u_q|\le Ca^{-3/2}Q$.

\emph{The characteristic derivative.} We have $D\tilde u=Du+D^2B+P\,Dg+g\,DP$. Here $|Dg|\le C$ and $|DP|=|D^2W|\le CK/a$, so $|D\tilde u|\le CK$. Finally
\[
\Bigl|\frac{gP}Q\,\tilde u_q\Bigr|\le C\,\frac{a|w|^3}Q\Bigl(Q+\frac{w^2}a\Bigr)\le C+C\,\frac{|w|^5}Q\le C .\qedhere
\]
\end{proof}

\subsection{The new surface}
For $(Y,q)\in\R^2$ let $\varphi$ be the characteristic through $(Y,q)$, and put
\[
y=Y-W(Y,q),\qquad s=\varphi(y),\qquad S=q+B(Y,q).
\]

\begin{lemma}\label{change}
The maps $(Y,q)\mapsto(y,s)$ and $(Y,q)\mapsto(Y,S)$ are homeomorphisms of $\R^2$, and they and their inverses are differentiable at every point.
\end{lemma}

\begin{proof}
Let $\Psi(\tau,\kappa)=(\tau,\varphi_\kappa(\tau))$, where $\varphi_\kappa$ is the characteristic through $(0,\kappa)$. The value $\varphi_\kappa(\tau)$ is continuously differentiable in $(\tau,\kappa)$, with positive derivative in $\kappa$, and there is exactly one characteristic through each point. So $\Psi$ is a bijection of $\R^2$. In the coordinates $(\tau,\kappa)$ the first map is
\[
(\tau,\kappa)\mapsto(\tau-W(\Psi(\tau,\kappa)),\kappa) .
\]
For fixed $\kappa$, its first component has the derivative $1-DW=P>0$ in $\tau$. It differs from $\tau$ by a bounded function, because $W$ is bounded. So it is an increasing bijection of $\R$. In the second map, $S$ has the derivative $Q>0$ in $q$ for fixed $Y$, and $S-q=B$ is bounded, so $q\mapsto S$ is an increasing bijection of $\R$. So $\Psi$ and the two maps are continuously differentiable bijections with invertible derivatives. By the inverse function theorem, their inverses are continuous and differentiable.
\end{proof}

Let $F$ be the homeomorphism $(y,s)\mapsto(Y,S)$, let $\Lambda(Y,q)=(Y,S)$ and $u^+=\tilde u\circ\Lambda^{-1}$, and put
\[
T=\sigma_{a^2}^{-1}\circ F,\qquad u'=a^{-2}\,u^+\circ\sigma_{a^2} .
\]

\begin{proof}[Proof of Proposition~\ref{step}]
\emph{The pair $(u',K')$.} We have $u'=a^{-2}\,\tilde u\circ\Lambda^{-1}\circ\sigma_{a^2}$. This function is bounded because $u$, $DB$ and $gP$ are. It is smooth because $\tilde u$ is smooth and $\Lambda$ is a smooth homeomorphism with invertible derivatives. We differentiate it at a point $m$. Put $p=\Lambda^{-1}(\sigma_{a^2}(m))$, and take $u$, $\tilde u$, $B$, $g$, $P$ and $Q$ at $p$. The derivative of $\Lambda$ at $p$ takes $(\eta,\xi)$ to $(\eta,B_Y\eta+Q\xi)$, so its inverse takes $(\eta,\xi)$ to $(\eta,(\xi-B_Y\eta)/Q)$. The derivative of $\sigma_{a^2}$ takes $(0,1)$ to $(0,a^4)$, and $(1,u'(m))$ to $(a^2,a^4u'(m))=a^2(1,\tilde u)$. Since $DB=B_Y+u(Q-1)$, we have $\tilde u-B_Y=uQ+gP$, so the inverse of the derivative of $\Lambda$ takes $(1,\tilde u)$ to $(1,u+gP/Q)$. Hence, at $m$,
\[
u'_s=\frac{a^2\,\tilde u_q}Q\qquad\text{and}\qquad\partial_yu'+u'\,\partial_su'=D\tilde u+\frac{gP}Q\,\tilde u_q .
\]
By Lemma~\ref{bounds}, $|u'_s|\le Ca^{1/2}\le1$ if $a$ is small, and the second expression is at most $CK$ in absolute value. So $(u',K')$ is admissible with $K'=CK$.

\emph{Tangent vectors.} Consider a differentiable curve in the plane of points $(y,s)$, and the corresponding points $(Y,q)$ and $(Y,S)$. Dots denote derivatives along the curve, and $u$, $W$, $B$, $P$, $Q$ and $g$ are taken at $(Y,q)$. Let
\[
\omega=\dot s-u(y,s)\dot y,\qquad \omega^+=\dot S-u^+(Y,S)\dot Y .
\]
The points $(y,s)$ and $(Y,q)$ are on the same characteristic $\varphi_\kappa$, where $\kappa$ may vary along the curve. Since $s=\varphi_\kappa(y)$ and $q=\varphi_\kappa(Y)$,
\[
\omega=\partial_\kappa\varphi_\kappa(y)\,\dot\kappa,\qquad \dot q-u\dot Y=\partial_\kappa\varphi_\kappa(Y)\,\dot\kappa .
\]
Hence $\dot q-u\dot Y=E\omega$, where $E$ is the quotient of the two derivatives $\partial_\kappa\varphi_\kappa(Y)$ and $\partial_\kappa\varphi_\kappa(y)$. By the formula for the derivative, $E=\exp\bigl(\int_y^Yu_s(\tau,\varphi_\kappa(\tau))\,d\tau\bigr)$. Since $|u_s|\le1$ and $|Y-y|=|W|\le Ca\le1$, we have $\frac13\le E\le3$. Differentiating $y=Y-W$ and $S=q+B$, we get
\[
\dot y=P\dot Y-W_qE\omega,\qquad \dot S=(u+DB)\dot Y+QE\omega .
\]
Hence $\omega^+=QE\omega-gP\dot Y$. Substituting $P\dot Y=\dot y+W_qE\omega$ and using \eqref{key},
\begin{equation}\label{cancel}
\omega^+=aE\omega-g\dot y .
\end{equation}
So, by Lemma~\ref{bounds},
\[
a\,|\dot Y|\le C\bigl(|\dot y|+|\omega|\bigr),\qquad|\omega^+|\le Ca\bigl(|\dot y|+|\omega|\bigr).
\]
Conversely, $E\omega=(\omega^++gP\dot Y)/Q$, and by \eqref{key}
\[
\dot y=P\dot Y-\frac{W_q}Q\bigl(\omega^++gP\dot Y\bigr)=\frac aQ\,P\dot Y-\frac{W_q}Q\,\omega^+ .
\]
Since $Q\ge a$, this gives
\[
|\omega|\le C\bigl(|\dot Y|+a^{-1}|\omega^+|\bigr),\qquad|\dot y|\le C\bigl(|\dot Y|+a^{-2}|\omega^+|\bigr).
\]
If $v=(\dot y,\dot s)$, then $|v|_u=|\dot y|+|\omega|$ and $|DT(v)|_{u'}=a^{-2}|\dot Y|+a^{-4}|\omega^+|$, by the definitions of $T$ and $u'$. This proves (i) and (ii).

\emph{Displacement.} Since $Y-y=W$ and $S-\varphi(Y)=S-q=B$, the bounds $|W|\le Ca$ and $|B|\le Ca^2$ give (iv). For (iii), the definitions give $\delta_{a^2}(G_{u'}(T(m)))=G_{u^+}(Y,S)$. Let $\Delta=|Y-y|$. Along $\varphi$ the derivative of $u$ is $Du$, so $u$ changes by at most $K\Delta$. Hence
\[
|u(Y,q)-u(y,s)|\le K\Delta\qquad\text{and}\qquad|q-s-u(y,s)(Y-y)|\le K\Delta^2 .
\]
By Lemma~\ref{dist}, the distance from $G_u(m)$ to $G_u(Y,q)$ is at most $K\Delta+\Delta+4(2K\Delta^2)^{1/2}\le10K\Delta\le CKa$. The points $G_u(Y,q)=(u,Y,q)$ and $G_{u^+}(Y,S)=(u+DB+gP,\,Y,\,q+B)$ have distance at most $|DB+gP|+4|B|^{1/2}\le Ca$ by Lemma~\ref{dist}.
\end{proof}

\section{Proof of the theorem on surfaces}\label{sec:iterate}

Let $C$ and $a_0$ be as in Proposition~\ref{step}, and let $0<\alpha<\frac23$. Put $\alpha'=\max(\alpha,\frac13)$. Since $2-3\alpha'>0$, we can fix $a$ with
\begin{equation}\label{choice}
0<a\le a_0,\qquad Ca\le\tfrac12,\qquad C^2a^2\le a^{3\alpha'} ,
\end{equation}
for example the smallest of $a_0$, $1/(2C)$ and $C^{-2/(2-3\alpha')}$. Then $a\le\frac12$, and $Ca^2\le\frac14$.
Start with $u_0=0$ and $K_0=1$, and apply Proposition~\ref{step} repeatedly with this $a$. We obtain admissible pairs $(u_j,K_j)$ and homeomorphisms $T_j$, with $(u_{j+1},K_{j+1})$ and $T_j$ coming from $(u_j,K_j)$. Put
\[
Z_j=T_{j-1}\circ\dots\circ T_0,\qquad h_j=\delta_{a^{2j}}\circ G_{u_j}\circ Z_j\colon\R^2\to\Hei .
\]
Thus $h_0(y,s)=(0,y,s)$. Write $\|\cdot\|$ for the $\ell^1$ norm on $\R^2$, and $|v|_j$ for $|v|_{u_j}$. By induction, $K_j\le C^j$ and, for every tangent vector $v$,
\begin{equation}\label{chain}
|DZ_j(v)|_j\le(Ca^{-3})^j\,\|v\|,\qquad \|v\|\le(Ca^2)^j\,|DZ_j(v)|_j .
\end{equation}

\subsection{The limit}
By Proposition~\ref{step}(iii) at the point $Z_j(v)$,
\[
\dc(h_{j+1}(v),h_j(v))\le a^{2j}\,CK_ja\le Ca\,(Ca^2)^j .
\]
By completeness, $h_j$ converges uniformly for $\dc$ to a map $h\colon\R^2\to\Hei$. Since $Ca\le\frac12$ and $Ca^2\le\frac14$,
\begin{equation}\label{tail}
\dc(h_j(v),h(v))\le\frac{Ca\,(Ca^2)^j}{1-Ca^2}\le(Ca^2)^j .
\end{equation}

\subsection{The H\"older bound}
Let $v,v'\in\R^2$ with $\|v-v'\|\le a^{3j}$. The map $Z_j$ takes the segment from $v$ to $v'$, parametrized by $[0,1]$, to a curve $(y(\tau),s(\tau))$ whose velocity has $|\cdot|_j$-norm at most $N=(Ca^{-3})^j\,\|v-v'\|\le C^j$, by \eqref{chain}. Let $x(\tau)=u_j(y(\tau),s(\tau))$ and $K=K_j$. Writing $D_j=\partial_y+u_j\,\partial_s$, we have
\[
\dot x=(D_ju_j)\,\dot y+(u_j)_s\,(\dot s-x\dot y),
\]
so $|\dot x|\le KN$. Moreover $|\dot y|\le N$ and
\[
\bigl|\dot s-x(0)\dot y\bigr|\le|\dot s-x\dot y|+|x-x(0)|\,|\dot y|\le N+KN^2 .
\]
By the mean value inequality, $|s(1)-s(0)-x(0)(y(1)-y(0))|\le N+KN^2$.
By Lemma~\ref{dist}, the distance between $G_{u_j}(Z_j(v))$ and $G_{u_j}(Z_j(v'))$ is at most $(K+1)N+4(N+2KN^2)^{1/2}$. Since $N\le C^j$ and $K\le C^j$, this is at most
\[
2C^{2j}+4(4C^{4j})^{1/2}=10\,C^{2j} .
\]
Applying $\delta_{a^{2j}}$ and \eqref{tail}, we get
\begin{equation}\label{stage}
\dc(h(v),h(v'))\le10\,(C^2a^2)^j+2(Ca^2)^j\le12\,(C^2a^2)^j .
\end{equation}

Let $0<\beta\le\alpha'$. Since $a\le1$, \eqref{choice} gives $C^2a^2\le a^{3\beta}$. Now let $0<\|v-v'\|\le1$, and let $j\ge0$ be an integer with $a^{3(j+1)}<\|v-v'\|\le a^{3j}$. Then $(C^2a^2)^{j+1}\le a^{3\beta(j+1)}<\|v-v'\|^\beta$, so \eqref{stage} gives
\[
\dc(h(v),h(v'))\le\frac{12}{C^2a^2}\,\|v-v'\|^{\beta} .
\]
If $\|v-v'\|>1$, then by \eqref{tail} with $j=0$ and Lemma~\ref{dist}, with $v-v'=(\eta,\rho)$,
\[
\dc(h(v),h(v'))\le2+\dc(h_0(v),h_0(v'))\le2+|\eta|+4|\rho|^{1/2},
\]
which is bounded for $v,v'$ in a bounded set. Since $\|v-v'\|\le2|v-v'|$, the map $h$ is $\beta$-H\"older on every bounded set for the Euclidean norm. For $\beta=\alpha'$ this shows that $h$ is continuous, and for $\beta=\alpha$ it is the bound in Theorem~\ref{surface}.

\subsection{Injectivity}
Let $\Pi\colon\Hei\to\R^2$ be the projection $(x,y,s)\mapsto(y,s)$. Then $\Pi\circ h_j=\sigma_{a^{2j}}\circ Z_j$. The map $I_j=Z_j^{-1}\circ\sigma_{a^{2j}}^{-1}$ of $\R^2$ is continuous, and $I_j(\Pi(h_j(v)))=v$ for all $v$. We show that $I_j$ converges uniformly.

Let $z\in\R^2$, and put $\zeta=\sigma_{a^{2j}}^{-1}(z)=(Y,S)$ and $m=(\sigma_{a^2}\circ T_j)^{-1}(\zeta)$. Then $I_j(z)=Z_j^{-1}(\zeta)$ and $I_{j+1}(z)=Z_j^{-1}(m)$. Let $\varphi$ be the characteristic of $u_j$ through $m=(y,s)$. By \eqref{chain} the derivative of $Z_j$ is invertible at every point, so $Z_j^{-1}$ is differentiable, and the second part of \eqref{chain} bounds its derivative. Both curves $\tau\mapsto(\tau,\varphi(\tau))$ and $\tau\mapsto(Y,\tau)$ have $|\cdot|_j$-speed $1$. The first joins $m$ to $(Y,\varphi(Y))$ and the second joins $(Y,\varphi(Y))$ to $(Y,S)$, over parameter intervals of lengths at most $Ca$ and $Ca^2$ by Proposition~\ref{step}(iv). By the mean value inequality, applied to their images under $Z_j^{-1}$, and the triangle inequality,
\[
|I_{j+1}(z)-I_j(z)|_\infty\le(Ca^2)^j(Ca+Ca^2)\le2Ca\,(Ca^2)^j
\]
for the maximum norm $|\cdot|_\infty$.
Hence $I_j$ converges uniformly to a continuous map $I\colon\R^2\to\R^2$. Let $v\in\R^2$. By Lemma~\ref{metrics}(v), $\Pi$ is continuous for $\dc$, so $\Pi(h_j(v))$ converges to $\Pi(h(v))$. Since $I_j(\Pi(h_j(v)))=v$, we get
\[
I(\Pi(h(v)))=v .
\]
Therefore $h$ is injective, and the inverse $h(\R^2)\to\R^2$ is the restriction of the continuous map $I\circ\Pi$. Thus $h$ is a topological embedding, which proves Theorem~\ref{surface}. \qed

\section{The formalization}\label{sec:lean}

Theorems~\ref{main} and~\ref{surface} are formalized in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib}. The definitions and the statements are as follows.

\begin{Verbatim}[fontsize=\footnotesize]
/-- The first Heisenberg group in exponential coordinates. -/
@[ext]
structure H where
  x : ℝ
  y : ℝ
  t : ℝ

/-- The product `(x, y, t)(x', y', t') = (x + x', y + y', t + t' + (x y' - y x') / 2)`. -/
noncomputable instance : Mul H :=
  ⟨fun p q ↦ ⟨p.x + q.x, p.y + q.y, p.t + q.t + (p.x * q.y - p.y * q.x) / 2⟩⟩

/-- An absolutely continuous horizontal curve on [0, 1]. -/
def Horizontal (γ : ℝ → H) : Prop :=
  AbsolutelyContinuousOnInterval (H.x ∘ γ) 0 1 ∧
  AbsolutelyContinuousOnInterval (H.y ∘ γ) 0 1 ∧
  AbsolutelyContinuousOnInterval (H.t ∘ γ) 0 1 ∧
  ∀ᵐ s ∂(volume.restrict (Set.Icc (0 : ℝ) 1)),
    deriv (H.t ∘ γ) s =
      ((γ s).x * deriv (H.y ∘ γ) s - (γ s).y * deriv (H.x ∘ γ) s) / 2

/-- The integral of the horizontal speed on [0, 1]. -/
noncomputable def horizontalLength (γ : ℝ → H) : ℝ≥0∞ :=
  ∫⁻ s in Set.Icc (0 : ℝ) 1,
    ENNReal.ofReal (Real.sqrt ((deriv (H.x ∘ γ) s) ^ 2 + (deriv (H.y ∘ γ) s) ^ 2))

/-- The Carnot–Carathéodory distance: the infimum of lengths of horizontal curves from `p`
to `q`. It is left-invariant (`ccEDist_mul_left`). -/
noncomputable def ccEDist (p q : H) : ℝ≥0∞ :=
  sInf {L : ℝ≥0∞ | ∃ γ : ℝ → H,
    γ 0 = p ∧ γ 1 = q ∧ Horizontal γ ∧ horizontalLength γ = L}

/-- For the Carnot–Carathéodory metric on the Heisenberg group, there are `α > 1/2` and a
homeomorphism from `ℝ³` onto it that is `α`-Hölder on every bounded set. -/
theorem exists_holder_homeomorph :
    ∃ _ : MetricSpace H, (∀ p q : H, edist p q = ccEDist p q) ∧
      ∃ α : ℝ≥0, 1 / 2 < α ∧
        ∃ F : EuclideanSpace ℝ (Fin 3) ≃ₜ H,
          ∀ B : Set (EuclideanSpace ℝ (Fin 3)), Bornology.IsBounded B →
            ∃ C : ℝ≥0, HolderOnWith C α F B

/-- Below two thirds, the plane admits a topological embedding into the
Heisenberg group that is Hölder on bounded sets. -/
theorem exists_holder_embedding :
    ∃ _ : MetricSpace H, (∀ p q : H, edist p q = ccEDist p q) ∧
      ∀ α : ℝ≥0, α < 2 / 3 →
        ∃ F : EuclideanSpace ℝ (Fin 2) → H,
          Topology.IsEmbedding F ∧
          ∀ B : Set (EuclideanSpace ℝ (Fin 2)), Bornology.IsBounded B →
            ∃ C : ℝ≥0, HolderOnWith C α F B
\end{Verbatim}

The first line of each theorem says that \texttt{ccEDist} is the distance of a metric on \texttt{H}, and the topology on \texttt{H} is the one of that metric. The symbol \texttt{≃ₜ} stands for homeomorphisms. The type \texttt{ℝ≥0} consists of the nonnegative real numbers. The proofs use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and nothing else is assumed. The proofs in this paper follow the formal proofs. The formal proofs write $\Hei$ and the functions $f_j$ in real coordinates and keep track of more constants in Sections~\ref{sec:step} and~\ref{sec:iterate}, and they include the proofs of standard facts that we only state here, such as the existence of characteristics and their dependence on the initial value. The upper bound $\frac23$ is cited from the literature and is not formalized.


\begin{thebibliography}{99}
\bibitem{BKP} Z.~M.~Balogh, A.~Kozhevnikov and P.~Pansu, \emph{H\"older maps from Euclidean spaces to Carnot groups}, preprint, 2025, \href{https://arxiv.org/abs/2508.16180}{arXiv:2508.16180}.
\bibitem{Franks} J.~Franks, \emph{Anosov diffeomorphisms}, in: Global Analysis (Berkeley, 1968), Proc. Sympos. Pure Math.~14, Amer. Math. Soc., 1970, 61--93.
\bibitem{Gromov} M.~Gromov, \emph{Carnot--Carath\'eodory spaces seen from within}, in: Sub-Riemannian geometry, Progr. Math.~144, Birkh\"auser, 1996, 79--323.
\bibitem{HS} P.~Haj\l asz and A.~Schikorra, \emph{On the Gromov non-embedding theorem}, Proc. Amer. Math. Soc. \textbf{154} (2026), 3973--3981, \href{https://arxiv.org/abs/2303.12960}{arXiv:2303.12960}.
\bibitem{HSdraft} P.~Haj\l asz and A.~Schikorra, \emph{H\"older embeddings of a disk into the Heisenberg group}, preliminary version, 6 September 2026, \url{https://sites.pitt.edu/~hajlasz/Gromov/Gromov_conjecture.pdf}.
\bibitem{Jung} D.~Jung, \emph{A variant of Gromov's problem on H\"older equivalence of Carnot groups}, J. Math. Anal. Appl., 2017, \href{https://doi.org/10.1016/j.jmaa.2017.06.085}{doi:10.1016/j.jmaa.2017.06.085}, \href{https://arxiv.org/abs/1702.05868}{arXiv:1702.05868}.
\bibitem{LDZ} E.~Le~Donne and R.~Z\"ust, \emph{Some properties of H\"older surfaces in the Heisenberg group}, Illinois J. Math. \textbf{57} (2013), no.~1, 229--249, \href{https://arxiv.org/abs/1205.0228}{arXiv:1205.0228}.
\bibitem{Lean4} L.~de~Moura and S.~Ullrich, \emph{The Lean~4 theorem prover and programming language}, in: Automated Deduction -- CADE~28, Lecture Notes in Comput. Sci.~12699, Springer, 2021, 625--635.
\bibitem{Mathlib} The mathlib Community, \emph{The Lean mathematical library}, in: Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020), ACM, 2020, 367--381.
\bibitem{Pansu} P.~Pansu, \emph{On the quasisymmetric H\"older-equivalence problem for Carnot groups}, Ann. Fac. Sci. Toulouse Math. (6) \textbf{29} (2020), no.~4, 951--969, \href{https://arxiv.org/abs/1604.02932}{arXiv:1604.02932}.
\bibitem{Schikorra} A.~Schikorra, \emph{H\"older maps under Pfaffian constraints}, preprint, 2026, \href{https://arxiv.org/abs/2607.03667}{arXiv:2607.03667}.
\bibitem{Shub} M.~Shub, \emph{Endomorphisms of compact differentiable manifolds}, Amer. J. Math. \textbf{91} (1969), 175--199.
\bibitem{WY} S.~Wenger and R.~Young, \emph{Constructing H\"older maps to Carnot groups}, J. Amer. Math. Soc. \textbf{38} (2025), no.~2, 291--318, \href{https://arxiv.org/abs/1810.02700}{arXiv:1810.02700}.
\bibitem{Zust} R.~Z\"ust, \emph{Some results on maps that factor through a tree}, Anal. Geom. Metr. Spaces \textbf{3} (2015), 73--92, \href{https://arxiv.org/abs/1408.5619}{arXiv:1408.5619}.
\end{thebibliography}
\end{document}